\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Counting Isospectral Potentials on a Unit Star},pdfauthor={Zhonghan Wang},pdfsubject={Preprint}}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}

\title{Counting Isospectral Potentials on a Unit Star}
\author{\href{https://orcid.org/0009-0005-0318-3804}{Zhonghan Wang}\\\small Independent Researcher}
\date{28 December 2026}
\begin{document}
\maketitle

\begin{abstract}
On a star with unit edge weights we count nonnegative real diagonal potentials with a given spectrum, modulo permutations of the leaves. If a prescribed positive eigenvalue has exact multiplicity $k\ge2$, the maximum count in dimension $n\ge k+2$ is $\lfloor(n-k)/2\rfloor$. It is attained with strictly positive potentials and no other repeated eigenvalue. At the boundary value zero the maximum drops to one whenever the positive-value maximum exceeds one. We obtain the upper bound by matching two coefficient recursions and prove attainability by separating two scales of roots. The small roots are controlled by a Laguerre polynomial.
\end{abstract}

\section{The counting problem}
Write $M=A(K_{1,n-1})+\operatorname{diag}(v)$ for the ordinary adjacency matrix of the star plus a nonnegative real diagonal. Fix the center and identify potentials under permutations of the leaves. For a real multiset $\Lambda$ of size $n$ let $N(\Lambda)$ count the resulting classes with spectrum $\Lambda$.
\begin{theorem}\label{th}
Fix $n\ge4$, $2\le k\le n-2$ and $x\in\R$. Among multisets containing $x$ exactly $k$ times,
\[
 \max_\Lambda N(\Lambda)=
 \begin{cases}
 0&x<0,\\
 1&x=0,\\
 \lfloor(n-k)/2\rfloor&x>0 .
 \end{cases}
\]
For $x>0$ one maximizing multiset has only simple eigenvalues away from $x$, and every realization of that multiset is strictly positive on the diagonal.
\end{theorem}

For example, take $n=6,k=2,x=3$. For either $d=1$ or $d=-1$ use center $3+d$, three leaves of value $3$ and two leaves $3+(-d\pm\sqrt{17})/2$. Both give the polynomial $y^2(y^4-10y^2+12)$ in $y=\lambda-3$.

General additive inverse eigenvalue results concern, among other questions, complex solutions with labeled coordinates \cite{fried,cobb}. Our count imposes reality, nonnegativity and leaf symmetry with all off-diagonal entries fixed. The star multiplicity rule is classical (see \cite[Theorem 2.1]{star}). We include the real argument to specify exactly where we impose the repeated leaves. The main issue for sharpness is simultaneous reality of the remaining leaves for all candidate centers of a single spectrum.

\section{Reduction and the boundary}
Subtract $xI$. For a group of $h$ leaves of common shifted value $b$, the zero-sum subspace contributes $h-1$ copies of $b$. On the orthogonal complement of all these subspaces the center $d$ couples to the normalized group vectors with weights $\sqrt h$. The compressed determinant at any distinct group value $b$ is $-h$ times the product of its differences from the other group values, hence nonzero. Away from those values its zeros are those of
\[
 y-d-\sum_b h_b/(y-b),
\]
whose derivative is strictly positive. The compression is real symmetric and has simple spectrum. Thus exactly $\kappa=k+1$ leaves must equal $x$ before shifting. In particular $x<0$ is impossible.

Set $m=n-k-1$, $r=\lceil m/2\rceil$, $s=r-1$, $u=m-r$. Thus $u=s$ or $s+1$, and $r=\lfloor(n-k)/2\rfloor$. Write $W$ for the monic polynomial of the other $m-1$ shifted leaves. Expanding the determinant along the center gives the shifted characteristic polynomial $y^kQ(y)$ with
\begin{equation}\label{eq}
 Q=(y-d)yW-\kappa W-yW'=y^{m+1}+\sum_{j=1}^{m+1}a_j y^{m+1-j}.
\end{equation}
Write $w_j=[y^{m-1-j}]W$ with $w_0=1$ and zero coefficients outside $0\le j<m$. Then
\begin{equation}\label{rec}
 a_j=w_j-dw_{j-1}-c_jw_{j-2},\qquad c_j=k+m+2-j .
\end{equation}
The center determines $W$ uniquely. For $x\ge0$ a solution of these equations is feasible precisely when $d$ is real and at least $-x$ and all roots of $W$ are real, nonzero and at least $-x$.

For $x=0$ suppose $(d_1,W_1),(d_2,W_2)$ give the same $Q$. On $y<0$ put $\rho=|y|^\kappa\exp(-y^2/2+d_1y)$. Subtraction in \eqref{eq} gives
\[
  (\rho(W_1-W_2))'=(d_2-d_1)\rho W_2 .
\]
The boundary terms vanish at both ends of the negative half-line. All roots of $W_2$ are positive, so its sign there is constant and nonzero. Integration forces $d_1=d_2$. Taking $\kappa$ zero leaves, distinct positive remaining leaves and a positive center attains one.

\section{Matching from both ends}
Regard $d$ as an indeterminate. Starting from $P_{-1}=0,P_0=1$ and $B_m=B_{m+1}=0$, compute
\begin{align*}
 P_j&=a_j+dP_{j-1}+c_jP_{j-2} &&(1\le j\le r),\\
 B_{j-2}&=(B_j-dB_{j-1}-a_j)/c_j &&(m+1\ge j\ge s+2).
\end{align*}
The recursions use disjoint blocks of input coefficients. They agree on their entire overlap precisely when
\[
 F=P_r-B_r=0,\qquad G=P_s-B_s=0 .
\]
Agreement lets us splice the sequences, giving all of \eqref{rec}. Each $P_j$ is monic of degree $j$ for $j\ge0$, and $\deg B_j\le m-1-j$ with the zero polynomial of degree $-\infty$. Hence $F$ is monic of degree $r$ and $\deg G\le u$. This proves the upper bound, including $m=1$.

\paragraph{Coordinates and a minimal presentation.}
Over a field of characteristic zero, after imposing the $\kappa$ repeated leaves, the full coefficient space of $Q$ is affinely isomorphic to that of arbitrary such $F,G$. Indeed $a_i$ for $1\le i\le r$ contributes a monic polynomial of degree $r-i$ to $P_r$ per unit change. The front block thus gives arbitrary monic $P_r$ by a triangular change. Write $P_s=J(P_r)$, where the linear part $J_0$ on differences lowers degree by at least one. In $H=B_s$ the coefficient of $a_j$, $s+2\le j\le m+1$, has degree $j-s-2$ with leading coefficient $(-1)^{j-s-1}/\prod_{h=s+2}^jc_h$. The back block gives arbitrary $H$ of degree at most $u$. Write $B_r=T(H)$ for the resulting degree-lowering linear map. Recover $H$ and $P_r$ by
\[
 (I-J_0T)H=J(F)-G,\qquad P_r=F+TH,
\]
since $J_0T$ is nilpotent.

For the polynomial ring $R$ in the input coefficients, multiplication by $G$ on the free module $R[d]/(F)$ presents $R[d]/(F,G)$ by an $r$ by $r$ matrix. Its determinant is the resultant with monic first argument. At a coefficient point the cokernel dimension equals $\deg\gcd(F,G)$ by the Euclidean algorithm. Specializing to $G=0$ forces at least $r$ generators in any presentation of this module. This minimality concerns preservation of the full reduced center algebra. It gives no lower bound for a scalar feasibility test and does not classify unrestricted complex diagonal solutions.

\section{Simultaneous realizations for fixed $x>0$}
For $m=1,2$ the bound is one. Take $\kappa$ leaves equal to $x$, a center greater than $x$ and, for $m=2$, one further leaf greater than $x$. Now suppose $m\ge3$.

\paragraph{Choosing the centers.}
Choose distinct positive $\beta_1,\ldots,\beta_r$ sufficiently near $1$ as specified below. For large $L$ use as $a_1,\ldots,a_r$ the coefficients after the leading one of $\prod_h(D-L\beta_h)$. Let $A_j(D)=\sum_{\ell=0}^j e_\ell D^{j-\ell}$ where $e_\ell$ are the descending coefficients of $\prod_h(D-\beta_h)$ including $e_0=1$. The front recursion gives, coefficientwise,
\[
 L^{-j}P_j(LD)=A_j(D)+O(L^{-2}).
\]
First prescribe the back block by $H=P_s$, so $G=0$. For $0\le i\le u$ let $T_iH=B_{s+i}$, in particular $T_0=I,T_1=T$. Put $C=\kappa+u$ and $C^{\underline i}=\prod_{h=0}^{i-1}(C-h)$. For $i\ge1$ and $j\ge0$, \eqref{rec} on the back block gives
\[
 [d^j] B_{s+i}=[d^{j+1}]\big(B_{s+i+1}-(C-i+1)B_{s+i-1}\big).
\]
Every substitution raises the coefficient index, so expansion terminates. Starting at $i$, the unique shortest path to $0$ takes $i$ downward steps. Other paths reaching $0$ take at least two extra steps, and the upper boundary $B_m$ vanishes. Thus $T_i(d^p)=0$ for $p<i$. Otherwise its leading term is $(-1)^i C^{\underline i}d^{p-i}$ and the rest has degree at most $p-i-2$ for $p\le u$. In particular $B_r(LD)=O(L^{s-1})$ on bounded sets. Therefore
\[
 L^{-r}F(LD)=\prod_h(D-\beta_h)+O(L^{-2}).
\]
By simplicity of the limiting roots there are $r$ distinct real centers $d_i=L(\beta_i+O(L^{-2}))$.

\paragraph{The two root scales.}
Fix $i$ and set $b_j=A_j(\beta_i)$ for $0\le j\le s$. Synthetic division gives $\sum_{j=0}^s b_j Z^{s-j}=\prod_{h\ne i}(Z-\beta_h)$. In the corresponding $W_i$ the front coefficients are $P_j(d_i)=L^j(b_j+O(L^{-2}))$ for $j\le s$. For $0\le a\le s$,
\[
 B_{s+a}(d_i)=L^{s-a}\big((-1)^a C^{\underline a} b_{s-a}+O(L^{-2})\big).
\]
Indeed, applying $T_a$ to $P_s$ lowers each surviving leading power by $a$, leaving precisely the truncation $A_{s-a}$ after scaling. For $u=s+1$ we have $B_{s+u}=0$. Consequently the coefficientwise limits are
\begin{align*}
 L^{1-m}W_i(LZ)&\longrightarrow Z^u\prod_{h\ne i}(Z-\beta_h),\\
 L^{u-s}W_i(Z/L)&\longrightarrow \sum_{a=0}^s(-1)^a C^{\underline a} b_{s-a} Z^{u-a}.
\end{align*}
In the second limit terms with $j<s$ vanish with factors $L^{-2(s-j)}$.

To choose the $\beta_h$, evaluate only the second limiting polynomial at coalesced parameters $\beta_h=1$. Then $b_j=(-1)^j\binom{s}{j}$ and the polynomial equals
\[
 (-1)^s s!\,Z^{u-s} L_s^{(C-s)}(-Z),\qquad
 L_s^{(C-s)}(-Z)=\sum_{j=0}^s\binom C{s-j}\frac{Z^j}{j!}.
\]
Here $C-s$ equals $\kappa$ or $\kappa+1$. The Laguerre zeros are simple and positive \cite[18.5.12 and 18.2(vi)]{dlmf}. Thus there are $s$ simple negative roots and, if $u=s+1$, a simple zero. Take disjoint bounded sign-changing intervals around these roots. By continuity the sign changes persist simultaneously for every $i$ when the parameters are distinct and close enough to one. Fix those parameters. The first limit now also has $s$ distinct positive roots away from zero. Using sign changes at both scales for sufficiently large common $L$ gives $u$ small roots of magnitude below $x/2$ and $s$ large positive roots for every $W_i$. These account for its full degree $u+s$, so all are simple. For $u=s$ none is zero, which completes this case.

\paragraph{Removing the extra zero for $u=s+1=r$.}
At this stage each $W_i$ has an extra simple zero. Keep $L$ and the front coefficients fixed. Replace $H$ by
\[
 H=(I+\varepsilon T)^{-1}(P_s+\varepsilon P_r)
\]
for small nonzero real $\varepsilon$. The inverse is a finite sum since $T$ lowers degree. For the new common input $Q$, we have $H=P_s+\varepsilon F$, hence $G=-\varepsilon F$. The coefficient of $d^r$ in $H$ is $\varepsilon$, so $B_{m-1}=(-1)^u C^{\underline u}\varepsilon\ne0$. All $r$ simple real centers persist and each leaf polynomial retains its simple real roots above $-x$ by continuity. The new nonzero constant term excludes zero for every center.

Adding $x$ back now gives strictly positive diagonals with the same spectrum. The compression argument shows that $x$ alone is repeated. The distinct centers exhaust the upper bound, proving Theorem~\ref{th}.

\paragraph{Finite checks.}
The accompanying script checks sample coefficient identities and sign intervals and tests the ranks of the affine maps in finite dimensions. The proof above is independent of these computations.
\section*{Contributions and use of AI}
Zhonghan Wang directed the research, set the objectives and verification criteria, reviewed and checked the arguments and results, and takes responsibility for the paper. Generative AI contributed substantially to the mathematical derivations, literature checks, implementation, verification and drafting. A separate model family examined selected anonymized arguments. The external model did not execute the certificates.

\end{document}